\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.12in,right=1.12in,top=1.04in,bottom=1.06in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage{fancyhdr}
\usepackage[pdfencoding=auto]{hyperref}
\definecolor{linkink}{RGB}{21,72,99}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
pdftitle={An improved upper bound on the packing density of regular tetrahedra},
pdfauthor={Jizhou Zhang},pdfsubject={Discrete geometry, packing bounds}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\title{\vspace{-2.6em}\Large\bfseries An improved upper bound on the packing density\\[2pt] of regular tetrahedra}
\author{Jizhou Zhang}
\date{\small December 17, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the upper density of a packing of congruent regular
tetrahedra in three dimensions is at most $1-1.93825624\cdot10^{-7}$.
The estimate holds for arbitrary orientations and without periodicity.
At each edge point we take a ball whose radius is proportional to the
distance to the nearest packing vertex. Two estimates on the edges
control the second moment of this distance and the overlap of the balls.
For the local problem, two tangent balls along an edge reduce large
face offsets to a cap problem. A finite computation with explicit
integer error bounds handles the remaining configurations.
\end{abstract}

\section{The bound}
A packing $\mathcal P$ is a family of congruent closed regular
tetrahedra in $\mathbb R^3$ with pairwise disjoint interiors.
Write $B(X,R)$ for the closed ball of radius $R$ centered at $X$.
We use a version of upper density in which the centers may vary,
\[
 \rho(\mathcal P)=\limsup_{R\to\infty}\sup_{X\in\mathbb R^3}
 \frac{\operatorname{vol}(B(X,R)\cap\bigcup_{T\in\mathcal P}T)}
      {\operatorname{vol}(B(X,R))}.
\]
This dominates the corresponding fixed-center upper density.

\begin{theorem}\label{thm:main}
Every such packing satisfies
\[
 \rho(\mathcal P)\le 1-\frac{8855233646149891}{45686599355233646149891}
 < 0.999999806174376 .
\]
\end{theorem}

Chen, Engel and Glotzer \cite{CEG} constructed a packing of density
$4000/4671$. Optimality of that packing remains open.
Gravel, Elser and Kallus \cite{GEK} proved a lower bound of
$2.6\cdot10^{-25}$ on the uncovered fraction, using balls centered
on edges. Recent preprints of Xiang \cite{Xiang} and
Zhang and Yang \cite{ZY} give lower bounds of
$8.42091720\cdot10^{-10}$ and $5\cdot10^{-8}$, respectively.
The fraction in Theorem~\ref{thm:main} is more than $3.87$ times
the latter stated bound.

We build on the edge integration and multi-radius spherical
constraints in \cite{Xiang}. Zhang and Yang \cite{ZY} integrate over
points at least $0.04$ from all vertices and use a radial weight
with constant integral on chords. Here the scale varies along
each edge, retaining the whole edge except for a finite set. For an edge point $p$, let $D(p)$ be the distance to the nearest vertex
among all tetrahedra. If $D(p)>0$, the ball of radius $cD(p)$ has a
uniform local deficit. Weighting this deficit
by $D(p)^2$ leaves an inverse-radius kernel after exchanging integrals.
The resulting overlap estimate is uniform even when $D(p)$ becomes
arbitrarily small.

\paragraph{Proof outline.}
Normalize the edge length to one. The altitude is $\sqrt{2/3}$ and
the volume is $v=\sqrt2/12$. Throughout, terminating decimals in
inequalities denote rationals. Set
\[
 c=0.0845,\qquad \theta=\arccos(1/3),\qquad
 \alpha=\theta/(2\pi),\qquad 0.195913276<\alpha<0.195913277 .
\]
The inequalities for $\alpha$ are verified in Section~\ref{sec:arithmetic}.
Lemma~\ref{lem:neighbors} limits the number of pieces in each edge
ball. Sections~\ref{sec:formula}--\ref{sec:four} prove that its
uncovered fraction is at least $b=0.000814968$. Finally,
Section~\ref{sec:global} applies two integral estimates to finite
subpackings and passes to the upper density. All data for the finite
inequalities are specified below.

\section{How many pieces meet an edge ball?}

We use normalized area on the sphere of radius $R$ about the origin,
denoted by $\sigma_R$. A wedge is the intersection of two half-spaces
whose outward unit normals have inner product $-1/3$. Its axis is the
line where their bounding planes meet. If the axis passes through
the origin, the wedge covers a fraction $\alpha$ of the sphere and
of the ball, by rotation about the axis.

\begin{lemma}\label{lem:shift}
Let $W=\{u:n_i\cdot u\le a_i,\ i=1,2\}$ be a wedge, and let $h$
be the distance from the origin to its axis. With $s^+=\max(s,0)$,
\[
 \sigma_R(W)\ \ge\ \alpha-
 \frac{(-a_1)^++(-a_2)^+}{4R}
 \ \ge\ \alpha-\frac{h}{2\sqrt{3}R}.
\]
\end{lemma}
\begin{proof}
For a uniform point $u$ on the sphere, $n_i\cdot u$ is uniform on
$[-R,R]$. On the circle $n_1\cdot u=t$, the values of $n_2\cdot u$
are symmetric about $-t/3$. For $t<0$, at most half of this circle
satisfies $n_2\cdot u\le0$. Thus among the points of the centered
wedge the first constraint removes at most $(-a_1)^+/(4R)$ of the
sphere. The other loss has the same bound with indices exchanged.
For the nearest axis point $w$, we have $a_i=n_i\cdot w$.
The sum of the positive parts is the maximum of the four numbers
$0,-n_1\cdot w,-n_2\cdot w,-(n_1+n_2)\cdot w$, bounded by
$2h/\sqrt{3}$.
\end{proof}

\begin{lemma}\label{lem:neighbors}
Fix $p$ on an edge of a unit regular tetrahedron of the packing,
called the root. Suppose $D=D(p)>0$ is the distance to the nearest
vertex of the entire packing. In $B(p,cD)$ the root is a wedge
centered on the edge. At most four other tetrahedra meet this ball
in positive volume. Each such intersection is a half-space or wedge
restricted to the ball, and its interior excludes $p$.
\end{lemma}
\begin{proof}
Translate $p$ to the origin and measure distances in units of $D$.
Since $D\le 1/2$, the new tetrahedron altitude is
$H=\sqrt{2/3}/D\ge2\sqrt{2/3}$. The two root faces opposite
the edge endpoints have distances at least $\sqrt{2/3}$ from the
origin, since each distance is $\sqrt{2/3}$ times the distance along
the edge to the corresponding endpoint. Thus the root is a centered
wedge even in the larger ball of radius $R=0.70$ used below.
No other tetrahedron contains the origin in its interior, since
root interior points approach the origin.

Write the four inequalities of a neighboring tetrahedron as
$n_i\cdot u\le -t_i$ with outward unit normals $n_i$.
Then $\sum_i t_i=-H$, by summing the signed distances to the
faces, and $t_i\le c$ because the tetrahedron meets the small ball.
At least one $t_i$ is nonnegative. For any triple of faces, say
the first three, the squared norm of their common vertex is
\begin{equation}\label{eq:threeplanes}
 \frac34\left(t_1^2+t_2^2+t_3^2+(t_1+t_2+t_3)^2\right)\ge1,
\end{equation}
since the inverse Gram matrix of the three normals is
$\frac34(I+\mathbf{1}\mathbf{1}^{\mathsf T})$.
For three planes meeting the small ball the left side would be
at most $9c^2<1$. Every plane missing the ball imposes a redundant
constraint there. This proves the description of the pieces.

To count neighbors we show that each occupies more than $0.161$
of the sphere of radius $R$. Call a face plane active here when
$|t_i|\le R$. Every inactive constraint is redundant throughout
the larger ball since $t_i\le c<R$.

\emph{At most two active planes.}
Take a point of the neighbor in the small ball. Moving the active
planes parallel to themselves through this point shrinks the
corresponding half-spaces. If only one plane is active, add a
second one through the same point making the prescribed wedge
angle. The resulting wedge has axis distance at most $c$.
Lemma~\ref{lem:shift} gives the lower bound
$0.1959-c/(2\sqrt3 R)>0.161$.

\emph{Four active planes.}
The four excluded caps have respective fractions $(R+t_i)/(2R)$.
The remaining area fraction is at least $H/(2R)-1>0.161$.

\emph{Three active planes.}
If two or more of the active $t_i$ were nonnegative,
\eqref{eq:threeplanes} would have left side at most
$\tfrac34(2c^2+2R^2)<1$, since $3c<R$.
Thus write the three offsets as $x,-y,-z$ with
$0\le x\le c$ and $0\le y\le z\le R$.
We claim
\[
 \tfrac12 y+z-x>0.652.
\]
Indeed, if the claim fails, then for fixed $x$ the pair $(y,z)$
lies in the triangle with vertices $(0,0),(0,T),(2T/3,2T/3)$,
where $T=0.652+x$. The quadratic form in
\eqref{eq:threeplanes} is convex, so it is enough to bound it at
these three vertices. Along each vertex it is convex in $x$
as well. Its maximum over the six endpoint evaluations at
$x=0,c$ is $0.971106375$, attained at $x=c$, $y=z=0.491$,
contradicting \eqref{eq:threeplanes}.

Start with $n_1\cdot u\le0$ and $n_2\cdot u\le0$.
Raising the second threshold to $y$ adds at least $y/(4R)$
to the area fraction, since at least half of each latitude
$n_2\cdot u=t>0$ satisfies the first inequality.
Lowering the first threshold to $-x$ costs at most $x/(2R)$.
Imposing $n_3\cdot u\le z$ then costs at most $(R-z)/(2R)$.
This leaves a fraction at least
\[
 \alpha+\frac{y/2+z-x-R}{2R}>
 0.1959+\frac{0.652-R}{2R}>0.161.
\]
Finally the spherical pieces have disjoint interiors up to
area-zero face sections, and $0.1959+5\cdot0.161>1$.
\end{proof}

\section{Fractions on balls and spheres}\label{sec:formula}
Rescale an edge ball to the unit ball centered at zero. By
Lemma~\ref{lem:neighbors} we have a centered root wedge and at most
four neighbors. Use inward normals for the neighbors. A wedge takes
the form
\[
 W(d,s)=\{x:n\cdot x\ge d,\quad m\cdot x\ge -s\},
 \qquad |n|=|m|=1,\quad n\cdot m=-1/3 .
\]
Choose the larger threshold first. We have $0\le d\le1$ and
$-d\le s\le1$, since the origin is outside the interior. A single
cap has $s=1$, and we may represent a missing piece by $d=s=1$.
In a smaller concentric ball we may drop inactive planes, rescale
and use the same convention. Pieces with no volume can be omitted.

For $0<r\le1$, let $S_r(d,s)$ and $V_r(d,s)$ denote the normalized
surface area and volume of this wedge on the sphere and in the ball
of radius $r$, respectively. They are nonincreasing in $d$ and
nondecreasing in $s$, also at the auxiliary box corners with $s<-d$.
On every sphere the sum of the fractions is at most one, since
boundaries in planes have zero spherical area.

\subsection{Evaluation}
For a primary cap with offset $a\in[0,r]$ the two fractions are
\[
 C_S(a)=\frac{r-a}{2r},\qquad
 C_V(a)=\frac{2r^3-3ar^2+a^3}{4r^3}.
\]
If $d\ge r$ or $s\le-r$, both wedge fractions vanish. Otherwise if
$s\ge r$ use $C_S(d),C_V(d)$. In the remaining cases set
\[
 Z=8r^2-9d^2-9s^2+6ds,\qquad a=d-3s,\qquad b'=3d-s .
\]
The two planes have a common line at squared distance $r^2-Z/8$
from zero, by inversion of their Gram matrix.
If $Z\le0$, the two open plane sections of the ball do not cross.
On the primary plane the second inequality holds throughout the
open section exactly when $3s>d$, as seen at the disk center $dn$.
On the second plane the first inequality holds throughout exactly
when $s>3d$, by testing $-sm$. Equality in either center test would
force $Z>0$. The maximum of $m\cdot x$ on the primary cap occurs on its
base disk, since $rm$ violates the primary inequality. Thus when
$3s\le d$ the fractions vanish. When $3s>d$ we have $s>0$.
For $s>3d$, the complementary cap $(-m)\cdot x\ge s$ lies inside
the primary cap, since the minimum of $n\cdot x$ on that cap occurs
on its base disk ($-rn$ is excluded). Subtract $C_S(s),C_V(s)$
from the primary fractions in this case. This accounts for a
spherical region with a hole. For $3s>d$ and $s\le3d$ keep the
entire primary cap up to its boundary. Indeed a segment from $dn$
to any interior point common to the primary and complementary caps
would cross the second plane at $n\cdot x>d$, which is impossible.

For $Z>0$ let $\operatorname{atan2}(y,x)$ be the argument of $x+iy$
in $[0,\pi]$ for $y\ge0$. Put
\begin{align*}
 u&=\operatorname{atan2}(\sqrt Z,a),&
 w&=\operatorname{atan2}(\sqrt Z,b'),&
 g&=\operatorname{atan2}(r\sqrt Z,r^2-3ds),\\
 F&=(r^2-d^2)u-a\sqrt Z/8,&
 G&=(r^2-s^2)w-b'\sqrt Z/8 .
\end{align*}
The fractions are
\begin{equation}\label{eq:wedge}
 S_r=\frac{rg-du+sw}{2\pi r},\qquad
 V_r=S_r+\frac{sG-dF}{4\pi r^3}.
\end{equation}
To see this, the circular section on the first plane has radius
$\sqrt{r^2-d^2}$ and is cut at signed distance $a/\sqrt8$ from
its center, by projecting the other normal onto this plane.
The retained arc has angle $2u$ and the segment has area $F$.
The other arc and segment follow by exchanging the two planes.
The spherical region is a disk bounded by the two arcs, since the
boundary circles meet transversely twice. Projecting the inward
normals onto the tangent plane gives interior angle $g$ at each
corner, with cosine
$(r^2-3ds)/(3\sqrt{(r^2-d^2)(r^2-s^2)})$.
The integrals of signed geodesic curvature on the arcs are $2du/r$
and $-2sw/r$, respectively, by the latitude-circle formula.
Gauss--Bonnet gives the first identity. The divergence theorem
applied to $x\mapsto x$ gives the second, the two planar fluxes
being $-dF$ and $sG$.

\subsection{Upper bounds on rectangles}\label{sec:dual}
For nonnegative weights $\lambda_r$ of finite support, write
\[
 H(d,s)=V_1(d,s)-\sum_r\lambda_r S_r(d,s),\qquad L=\sum_r\lambda_r.
\]
Disjointness on each sphere gives an upper bound on the occupied
fraction in the unit ball of
\begin{equation}\label{eq:dual}
 \alpha+(1-\alpha)L+\sum_i H(d_i,s_i),
\end{equation}
where $i$ runs over the neighbors. The same weights must be used
for every neighbor in this inequality.

Here is the rectangle bound used in both applications of \eqref{eq:dual}.
For $T>0$ define
\[
 A(T,z)=\arccos\!\left(\max(-1,\min(1,z/\sqrt{8T}))\right),\qquad
 J(T,z)=T A(T,z)-z\sqrt{\max(0,8T-z^2)}/8 .
\]
Both are zero when $T\le0$. These are the half-angle and area of
a disk segment cut at $z/\sqrt8$. Along either coordinate, almost
everywhere, the derivatives in the directions $-d$ and $+s$ have
the common form
\[
 \mathcal D H=\frac{3J(1-p^2,z)}{4\pi}
   -\sum_r\lambda_r\frac{A(r^2-p^2,z)}{2\pi r},
 \qquad (p,z)=(d,d-3s)\text{ or }(s,3d-s)
\]
respectively. This follows by slicing the ball and sphere at fixed
height along the corresponding normal. In particular the functions
are absolutely continuous on each such coordinate line, including
across changes of formula.

Use independent ranges for $p,z$ on the rectangle. If $z\in[a_0,b_0]$
and $r^2-p^2\in[T_0,T_1]$, the lower and upper bounds for $J$ are
$J(T_0,b_0)$ and $J(T_1,a_0)$ by disk inclusion. If $T_1\le0$ both
bounds for $A$ are zero. Otherwise use
\[
\begin{array}{ll}
 A_{\min} =
 \begin{cases}
 0&T_0\le0,\\
 A(T_0,b_0)&T_0>0,\ b_0\ge0,\\
 A(T_1,b_0)&T_0>0,\ b_0<0,
 \end{cases}
&
 A_{\max} =
 \begin{cases}
 A(T_1,a_0)&a_0\ge0,\\
 \pi&a_0<0,\ T_0\le0,\\
 A(T_0,a_0)&a_0<0,\ T_0>0 .
 \end{cases}
\end{array}
\]
The change of endpoint for a negative numerator follows directly
from the clipped cosine. Subtract upper arc bounds from the lower
disk bound for the derivative minimum and reverse these choices
for its maximum. Let $M_d,M_s$ be the larger absolute endpoint in
each resulting interval. For midpoint $(d_0,s_0)$ and half-widths
$\Delta_d,\Delta_s$ the resulting upper bound is
\begin{equation}\label{eq:rectangle}
 H(d_0,s_0)+M_d\Delta_d+M_s\Delta_s.
\end{equation}
Integration along two coordinate segments proves the bound.

\subsection{Integer conventions for the finite checks}\label{sec:arithmetic}
The implementation uses coordinate scale $U=100000\cdot2^{24}$
except in the uniform grid specified below. The calculations use integer coordinates for all box endpoints,
evaluation points and radii. Each box includes all real parameters
between its endpoints.
Fractions and angles use scale $P=10^{20}$. An error allowance
$E=10^9$ in these units represents $10^{-11}$. The following
specifies the arithmetic in the angular kernel of \texttt{verify.py}. It is included
to make the finite tests reproducible without a choice of
floating-point library.

Use $\Pi=314159265358979323846=\lfloor P\pi\rfloor$, checked by
Machin's identity $16\arctan(1/5)-4\arctan(1/239)=\pi$ with
20 and 21 terms of the alternating series for each endpoint.
Square roots of nonnegative integers $Z$ use $\lfloor\sqrt{ZP^2}\rfloor/P$.
In $g$ multiply this approximation by the integer $r$. For $Z>0$
the relative error is at most $1/P$, so the error in the argument
is at most $2/P$, since the derivative with respect to the
logarithm of the positive numerator has magnitude at most $1/2$.

Reduce the argument by reflection and coordinate exchange to a
slope in $[0,1]$. For slope $t>1/2$ subtract $\pi/4$ from the angle
by replacing $t$ with $(t-1)/(t+1)$. Round the resulting slope down
to $a/P$. Set $q=\lfloor a^2/P\rfloor$ and start at $h=0$.
For $j=35,\ldots,0$ replace
\[
 h\ \longleftarrow\
 \left\lfloor P/(2j+1)\right\rfloor-\left\lfloor qh/P\right\rfloor .
\]
Return $\lfloor ah/P\rfloor$ and undo the reductions using
$\Pi,\lfloor\Pi/2\rfloor,\lfloor\Pi/4\rfloor$. Treat axis directions
directly. We have $|a|\le P/2$. The omitted tail is bounded by
$2^{-73}/73<1/P$. The exact Horner suffixes have absolute value
at most $4/3$, so the normalized error per recurrence is at most
one quarter of its predecessor plus $(2+4/3)/P$. This gives less
than $5/P$ for the last suffix. Including the slope, numerator,
final multiplication and quadrant reductions, each angle has
error less than $32/P$.

Use integer floors for the scaled cap fractions (including a difference of caps as a single quotient), the two terms
of \eqref{eq:wedge} (surface and volume correction separately),
and the scaled product $z\sqrt{\max(0,8T-z^2)}/8$ in $J$.
For clarity, in integer coordinates the disk term in the derivative
uses $3J/(4\pi U^2)$ and each arc term uses $U A/(2\pi r)$.
Use the scaled angles and $\Pi$ in these rational expressions,
flooring once per scaled term after multiplication by its weight.
For a rectangle midpoint, floor the weighted surface sum once after
summing, then subtract it from the scaled volume. In
\eqref{eq:rectangle} floor each scaled variation separately
after multiplying by the corresponding half-width in parent units.

Here are explicit conservative error bounds. In a crossing formula
$|d|,|s|\le r$, $|a|,|b'|\le4r$ and $\sqrt Z\le3r$.
Thus each segment area divided by $r^2$ has error below $35/P$,
and the two fractions each have error below $200/P$, including
division by the approximated $\pi$ and final rounding. The same
segment bound holds with $U^2$ in the denominator for the disk
derivative, since $|z|\le4U$. Each unweighted arc derivative in the dual bound has
error below $500/P$, since $r/U\ge 0.03$,
$\pi>3$ and $(32+1)/(2\cdot 3\cdot 0.03)<500$.
There are at most 32 terms and $L\le2$. Consequently the errors
in each derivative endpoint are below $2000/P$ and the error
in \eqref{eq:rectangle} is below $10^4/P$, since the half-widths
are at most one. Adding $E$ to the final scaled rectangle bound
therefore suffices. Individual surface and volume tests use the
same allowance per fraction. Evaluating $S_1(0,0)$ this way also
verifies the bounds on $\alpha$ used throughout.

\section{Separation of caps and the near cap estimate}\label{sec:near}

We work in the unit ball with the centered root wedge. Each neighbor
has parameters $(d,s)$ as above, with $0\le d\le 1$ and $-d\le s\le 1$.
A cap has $s=1$ and can be empty ($d=1$). All pieces have disjoint
interiors. We first extract a constraint that uses the orientation
of the root even though the orientations of its neighbors will be
discarded.

\begin{lemma}\label{lem:pair}
Let $(d,s_1),(e,s_2)$ be two neighbors and $q=\min(s_1,s_2)>0$.
Then $d+e\ge q/\sqrt{3}$ and
\begin{equation}\label{eq:pair}
 10q^2\le 30(d^2+e^2)+49de .
\end{equation}
\end{lemma}

\begin{proof}
Both assertions hold if either $d$ or $e$ is at least $q$.
Otherwise the neighbors reduce in the concentric ball of radius $q$
to caps with axes $n_1,n_2$ and angular radii
$\pi/2-\beta_i$, where $\beta_1=\arcsin(d/q)$ and
$\beta_2=\arcsin(e/q)$. Their axes are separated by at least
$\pi-\beta_1-\beta_2$.

Let $K$ be the closed infinite cone of the root and
$K^\circ=\{z:z\cdot x\le 0\text{ for every }x\in K\}$.
Each unit vector $u\in K$ satisfies $n_i\cdot u\le\sin\beta_i$,
since strict inequality in the other direction would give an
interior overlap after a small perturbation. Project $n_i$ onto
$K$, writing the projection as $p$. The projection inequality
$(n_i-p)\cdot(x-p)\le0$ for $x\in K$, applied first to $0$ and $2p$,
shows that $n_i-p$ lies in $K^\circ$ and is orthogonal to $p$.
Thus $|p|\le\sin\beta_i$ and $n_i$ is within angle $\beta_i$
of the unit arc in $K^\circ$. This arc lies perpendicular to the
edge and has length $\pi-\theta$ for
$\theta=\arccos(1/3)$, the root dihedral angle. The triangle
inequality gives
\[
 \pi-\beta_1-\beta_2\le\pi-\theta+\beta_1+\beta_2 .
\]
In particular $\beta_1+\beta_2\ge\theta/2$.
Reducing the angles to have sum $\theta/2$ can only decrease the sum
of their sines, which is then at least $\sin(\theta/2)=1/\sqrt{3}$.
Also, with $x=d/q$ and $y=e/q$, the cosine addition formula gives
$\sqrt{(1-x^2)(1-y^2)}\le\sqrt{2/3}+xy$.
Squaring and using $2\sqrt{6}<4.9$ proves \eqref{eq:pair}.
\end{proof}

\begin{lemma}\label{lem:two}
With at most two neighbors the uncovered fraction is at least $0.054$.
\end{lemma}

\begin{proof}
Suppose it is smaller. Since $\alpha<0.196$ and each neighbor
occupies at most half the ball, there must be two neighbors,
each occupying more than $0.25$. Thus $s_i>0$ (otherwise its
fraction is at most $\alpha$) and $d_i<0.35$ by the cap formula
$C(t)=1/2-3t/4+t^3/4$. Write $q=\min(s_1,s_2)$ and
$D_0=d_1+d_2$. The two primary caps have total fraction at most
$1-0.719D_0$, since $3/4-0.35^2/4>0.719$.

For the neighbor with $s_i=q$ write its two inequalities as
$n\cdot x\ge d_i$ and $m\cdot x\ge-q$. At height
$t=-m\cdot x\in(q,1)$ the primary cap is cut away. In the
cross-sectional disk, the condition on $n$ has the form
$y\ge (3d_i-t)/\sqrt{8}$ in a suitable orthonormal coordinate $y$,
since $n\cdot(-m)=1/3$. At least half the disk remains in the primary
cap, less a strip of width $(3d_i-t)_+/\sqrt{8}$ and length at most
$2$. Here $z_+=\max(z,0)$. The normalized strip area is at most
$9(d_i-t/3)_+/(2\pi\sqrt8)$ and $9/(2\pi\sqrt8)<0.51$.
Dividing by the volume of the unit ball, we find that one minus the sum of the two neighbor fractions is at
least
\[
 0.719D_0+\int_q^1\left[\tfrac38(1-t^2)-0.51(D_0-t/3)_+\right]\,dt .
\]
This expression increases with $D_0$ because $0.719>0.51$.
Insert $D_0=0.577q$, a lower bound by Lemma~\ref{lem:pair},
and extend the integral of the penalty term to infinity.
The extended penalty equals
$0.51\cdot \tfrac32(0.577-1/3)^2 q^2<0.046q^2$.
The result is at least
\[
 \tfrac14 + 0.039q - 0.046 q^2+\tfrac18 q^3 \ \ge\ \tfrac14 ,
\]
where the quadratic after factoring out $q$ has negative
discriminant. This contradicts the assumed combined fraction
greater than $0.75$.
\end{proof}

\begin{lemma}\label{lem:three}
With one cap and at most two additional neighbors, the uncovered
fraction is at least $0.015$.
\end{lemma}

\begin{proof}
If this fails, all three neighbors have positive volume in the
concentric ball of radius $t=0.66$, by Lemma~\ref{lem:two} and
$0.054t^3>0.015$. Index the cap by $0$ and sort the other neighbors
so that $s_1\ge s_2$. Thus
\[
 d_i\in[0,t],\qquad s_0=1,\qquad s_1,s_2\in[-t,1].
\]
We describe the complete box test in \texttt{cap\_two}.
For a box $[x_i,y_i]\times[l_i,h_i]$ for each pair $(d_i,s_i)$,
discard if $y_i+h_i<0$ for any $i$, or if
\eqref{eq:pair} fails with $q=l_j>0$, $d=y_i$, $e=y_j$
for any $i<j$. Also discard if for some $i$, abbreviating $x=x_i$,
$h=h_i$, we have
\begin{equation}\label{eq:miss}
 x>3h,\qquad 9(x^2+h^2)-6xh>8t^2 .
\end{equation}
Indeed, the wedge with offsets $(x,h)$ contains all wedges in
that box for fixed normals. When $x>3h$, the point of least norm
in this enlarged wedge is on both planes. Its coefficients along
the normals are $3(3x-h)/8$ and $3(x-3h)/8$, both positive,
so every feasible point has at least as large a projection on its
direction. Its squared norm is the left side of the second test
divided by $8$.

For each $100r\in\{5,10,15,20,25,30,40,50,60,70,80,90,100\}$,
we must have
\[
 \alpha+\sum_{i=0}^2 S_r(y_i,l_i)\le 1,\qquad
 \alpha+\sum_{i=0}^2 V_r(x_i,h_i)\ge 1-0.015/r^3 .
\]
The first follows from disjointness on spheres up to sets of area
zero and the second from inclusion of the smaller ball in the unit
ball. Both use monotonicity in each offset. For either sum we pad
by $4E$ in the favorable direction in units of $1/P$,
and round $0.015P/r^3$ upward. Discard on any certified violation.
Otherwise select the longest coordinate interval after doubling
the lengths in the $d$ coordinates, taking the first tie in order
$d_0,s_0,d_1,s_1,d_2,s_2$. Split into closed halves at the
integer midpoint rounded down in units of $1/U$.
Replace $l_1$ by $\max(l_1,l_2)$ and $h_2$ by $\min(h_1,h_2)$
in each child and omit empty boxes. Every split is checked to be
interior. The traversal visits $440189$ boxes including the initial
box, with every leaf discarded.
\end{proof}

\begin{lemma}\label{lem:near}
With a cap at distance at most $0.475$ and at most three additional
neighbors, the uncovered fraction is at least $0.01008$.
\end{lemma}

\begin{proof}
Set $N=400$ and $M=2000$. For each $c=1,\ldots,190$ let the
distinguished cap distance be in $[(c-1)/N,c/N]$.
Cover the other neighbors by boxes
\[
 Nd\in[i,i+1],\quad Ns\in[j,j+1],\qquad
 0\le i<N,\quad -i-1\le j<N .
\]
The lower index for $j$ uses $s\ge-d$. A box with $j>0$ is used
only if $10j^2\le30((i+1)^2+c^2)+49(i+1)c$ by
Lemma~\ref{lem:pair}. The condition persists as $c$ increases,
so a box need only be inserted once.

Use superscripts $-$ and $+$ for a computed fraction decreased or
increased by $E/P$, respectively, and abbreviate $S_1,V_1$ to $S,V$.
Assign each retained box an integer cost $k$ and a volume bound $w$ by
\[
 k=\max\!\left(0,\left\lfloor M S^-((i+1)/N,j/N)\right\rfloor\right),
 \qquad w= V^+(i/N,(j+1)/N).
\]
The cost divided by $M$ is a lower bound on its area fraction,
and $w$ is an upper bound on its volume fraction.
Let $F(a)$ be the maximum of $0$ and all $w$ with cost at most $a$,
computed by prefix maxima. The sum of the three costs cannot exceed
\[
 B=\left\lfloor M(1-\alpha^- - S^-(c/N,1))\right\rfloor .
\]
Missing neighbors can be given cost and volume zero.
Increasing the three budgets until they sum to $B$ and sorting them
does not reduce their combined bound. Thus the uncovered fraction
is at least
\[
 1-\alpha^+ - V^+((c-1)/N,1)
 -\max_{0\le a\le b\le B-a-b}
 \bigl(F(a)+F(b)+F(B-a-b)\bigr).
\]
The maximum ranges over integers. Using coordinate scale $N$
in this test, the minimum of the displayed lower bound over all
$190$ intervals, multiplied by $P$, is
$1008609078098624949$. This exceeds $0.01008P$.
\end{proof}

\section{The far cap estimate}

\begin{lemma}\label{lem:far}
In the unit ball take a centered root wedge, a cap at distance
$t\in[0.475,1]$ from the center and at most three further wedges or
caps. They have disjoint interiors and none contains the center in
its interior. A cap at $t=1$ may stand for an absent piece.
The uncovered fraction is at least $0.0055$.
\end{lemma}

\begin{proof}
Write $g=0.0055$. Suppose the uncovered fraction is smaller than $g$.
The three additional pieces must all meet the open ball of radius
$0.47$ in positive volume. Otherwise Lemma~\ref{lem:two} applied after
rescaling gives at least $0.054(0.47)^3>g$ uncovered volume as a fraction
of the unit ball. Thus their parameters satisfy
\[
  0\le d_i\le 0.47,\qquad -d_i\le s_i\le1,\qquad s_1\ge s_2\ge s_3,
\]
after relabeling. Moreover $\min(t,s_1)<0.716$. Otherwise the
distinguished cap disappears in the concentric ball of radius $0.716$
and the first additional piece is a cap there. Lemma~\ref{lem:three}
then gives at least $0.015(0.716)^3>g$.

\smallskip
\noindent\textit{Joint bounds.}
Set $(d_4,s_4)=(t,1)$. At each concentric radius $0<r\le 1$ we have
\begin{equation}\label{eq:far-radial}
 \sum_{i=1}^4 S_r(d_i,s_i)\le1-\alpha,\qquad
 \sum_{i=1}^4 V_r(d_i,s_i)>1-\alpha-g/r^3.
\end{equation}
Indeed the absolute empty volume in the smaller ball cannot exceed that
in the unit ball. Choose nonnegative weights $\lambda_r$ with sum
$L\le1$ and set $H=V_1-\sum_r\lambda_r S_r$.
A necessary condition, by the area bounds and the volume bound at $1$, is
\begin{equation}\label{eq:far-dual}
 \alpha+(1-\alpha)L+H(t,1)+\sum_{i=1}^3 H(d_i,s_i)>1-g .
\end{equation}
The following lists give $(r,\lambda_r)$, with the row chosen by
the initial interval for $t$. Either adjacent choice is valid at a
shared endpoint.
\[
\begin{array}{c|l}
  t & (r,\lambda_r)\\ \hline
 {[0.475,0.85]} & (0.5,0.30),\ (1,0.70) \\
 {[0.85,0.93]} & (0.53,0.14),\ (0.44,0.09),\ (0.30,0.03),\ (0.665,0.35),\ (1,0.31)\\
 {[0.93,1]} & (0.53,0.14),\ (0.44,0.09),\ (0.30,0.03),\ (0.665,0.50)
\end{array}
\]
For fixed weights $H(t,1)$ is convex between consecutive radius knots.
Indeed the unit cap volume $(2-3t+t^3)/4$ is convex and each cap
surface fraction $\max(0,1-t/r)/2$ is affine on each such interval.
The eight initial intervals listed at the end of this proof
include a split at $0.5$. None contains a radius knot in its interior. Hence the
larger of the two endpoint values bounds the cap score on every
subinterval of an initial interval.
We use the rectangle derivative bound for each other score separately.
This accommodates the full range $s_i\le1$.

\smallskip
\noindent\textit{Box verification.}
The following describes the exhaustive calculation in \texttt{run\_far}.
Start with three copies of $[0,0.47]\times[-0.47,1]$ followed by the
cap interval times $\{1\}$. Write each rectangle as
$[x_i,y_i]\times[\ell_i,h_i]$ and apply these tests.

\begin{enumerate}
\item Discard if $\min(\ell_1,x_4)\ge0.716$ or if any
$y_i+h_i<0$. Discard if for some $i\le3$,
\[
 x_i>3h_i,\qquad 9(x_i^2+h_i^2)-6x_i h_i>8(0.47)^2.
\]
Indeed the most inclusive corner $(x_i,h_i)$ then misses the inner
ball. The minimum norm point lies on both planes, since the two
multipliers are $3(3x_i-h_i)/8$ and $3(x_i-3h_i)/8$, both positive.
For $i\le3$ and each $j$ with $j=4$ or $1\le j<i$ use
Lemma~\ref{lem:pair} to discard if
$10\max(0,\ell_i)^2>30(y_i^2+y_j^2)+49y_i y_j$.
\item Discard if the upper bound in \eqref{eq:far-dual} is at most
$1-g$. Use $0.195913277$ in place of $\alpha$ here, as $1-L\ge0$.
\item Test \eqref{eq:far-radial} at the radii
$0.2,0.3,\ldots,1$ and $0.25,0.35,0.45,0.55,0.75$.
For the area sum use $(y_i,\ell_i)$ as lower corners, and for the
volume sum use $(x_i,h_i)$ as upper corners. Discard if the lower
area sum exceeds $0.80408673$, or if the upper volume sum is below
$0.80408671-g/r^3$. For each sampled sum, pad outward by $4E$ in units of $1/P$ and
round $gP/r^3$ up. For the cap term in \eqref{eq:far-dual},
pad each volume or surface fraction separately by $E/P$ in the
direction increasing the upper bound.
\item Otherwise bisect a coordinate of greatest weighted width, giving
$d$ coordinates twice the weight of $s$ coordinates. Break ties by
larger piece index, then by preferring $s$. Split at the midpoint rounded down in units of
$1/U$, checking that the split is interior. Keep both closed halves.
When $s_i$ is split, propagate a raised lower bound to all earlier
wedges and a lowered upper bound to all later wedges. Drop only empty
rectangles.
\end{enumerate}

Each test therefore either rules out a counterexample or retains it in a
child. The stacks empty with the following numbers of boxes processed,
including the initial boxes.
\[
\begin{array}{c|r@{\qquad}c|r}
 t & \text{Boxes} & t & \text{Boxes}\\ \hline
 {[0.475,0.500]} & 6\,241  & [0.620,0.720] & 31\,357 \\
 {[0.500,0.525]} & 8\,409  & [0.720,0.850] & 97\,127 \\
 {[0.525,0.560]} & 13\,535 & [0.850,0.930] & 453\,867 \\
 {[0.560,0.620]} & 16\,857 & [0.930,1]    & 322\,087
\end{array}
\]
This exhausts the possibilities.
\end{proof}

\section{Two balls along the edge}\label{sec:four}

It remains to treat four neighbors with no designated cap.
When every plane is close to the center, one set of surface
weights suffices. If a plane is far from the center, using two
tangent balls along the root axis recovers enough volume to
apply the cap bounds.

\begin{lemma}\label{lem:small}
Suppose all four neighbors satisfy $0\le d\le 0.42$ and $|s|\le 0.42$.
The uncovered fraction is at least $0.000815$.
\end{lemma}
\begin{proof}
In \eqref{eq:dual} use the following weights, whose sum is
$0.913155886$. Both columns below are used together.
\[
\begin{array}{rr@{\qquad\quad}rr}
\toprule
100r&10^9\lambda_r&100r&10^9\lambda_r\\
\midrule
  6& 888128&32&6249533\\
 14&2788001&34&6482216\\
 18&1923900&36&6921092\\
 20&4213752&38&7867252\\
 22&2257658&40&7909783\\
 24&1966138&44&6923667\\
 26&5412244&66&120178829\\
 28&2696305&68&722866303\\
 30&5611085&&\\
\bottomrule
\end{array}
\]
For a single neighbor, cover $[0,0.42]\times[-0.42,0.42]$ as follows.
On each rectangle let $B$ be \eqref{eq:rectangle} with the padding
specified in Section~\ref{sec:arithmetic}. Accept the rectangle if
\[
 \alpha^++(1-\alpha^+)L+4B\le 1-0.000815 ,
\]
where $\alpha^+$ uses coordinate scale $U$ and padding $E/P$.
Otherwise bisect in the direction with greater computed variation
$M_d\Delta_d$ or $M_s\Delta_s$ before padding, preferring $d$ on ties.
Both integer midpoint coordinates are checked for exact divisibility
on every visit, and each split is interior. Retain both closed halves.
This test in \texttt{small} processes $6041$ rectangles including
the root and accepts every leaf. It supplies the same upper bound
on $H$ for each of the four neighbors, which may belong to different
leaves. Substitution in \eqref{eq:dual} proves the claim.
\end{proof}

\begin{proposition}[Local uncovered volume]\label{prop:local}
In every edge ball of Lemma~\ref{lem:neighbors}, the fraction
of volume outside the packing is at least
\[
 b=0.000814968.
\]
\end{proposition}
\begin{proof}
In the rescaled unit ball a cap, including an empty cap when there
are fewer than four neighbors, gives $0.0055$ by
Lemmas~\ref{lem:near} and~\ref{lem:far}. For four genuine wedges
Lemma~\ref{lem:small} deals with all but the following case.
Some defining plane of a neighbor is at distance at least $t=0.42$
from the center. Let the $z$ axis be the axis of the root wedge.
Orient it so that signed distance to this plane, taken positive
on the side of the origin, has the form $t'+kz$ along the axis,
where $t'\ge t$ and $0\le k\le1$.

Starting from $z=1$, fit two consecutive balls along the axis.
The first has right endpoint $1$, and the second has right
endpoint equal to the first ball's left endpoint. A ball with
right endpoint $e$ and radius $r$ has center $z=e-r$.
Solving $r=t+k(e-r)$ successively gives
\[
 r_1=\frac{t+k}{1+k},\qquad r_2=\frac{(t+k)(1-k)}{(1+k)^2}.
\]
Omit a zero radius. Since $r_1+r_2=2(t+k)/(1+k)^2\le1$,
the balls are contained in the unit ball and their interiors
are disjoint. At each center the signed distance to the plane is at least the ball's
radius. Thus the selected face constraint either excludes the
whole open ball or can be dropped, leaving at most one cap from
that neighbor. Each center is on the root axis, so no neighbor
contains it in its interior. Re-representing the other pieces in
each ball gives the hypotheses of the cap lemmas.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2.15, line cap=round, font=\small]
 \draw[black!65,line width=0.7pt] (0,0) circle (1);
 \filldraw[fill=teal!9,draw=teal!75!black,line width=0.8pt]
   ({29/60},0) circle ({31/60});
 \filldraw[fill=teal!9,draw=teal!75!black,line width=0.8pt]
   ({-17/45},0) circle ({31/90});
 \draw[->,thin] (-1.14,0)--(1.22,0) node[right] {$z$};
 \draw[thick,blue!60!black] (-1.06,{(0.42-0.212)/sqrt(0.96)})
  -- (1.1,{(0.42+0.22)/sqrt(0.96)}) node[right] {selected plane};
 \foreach \x/\i in {0.483333/1,-0.377778/2} {
  \fill (\x,0) circle (0.018);
  \node[below] at (\x,0) {$z_{\i}$};
 }
 \draw[densely dashed] ({29/60},0) -- ({29/60-0.2*31/60},{sqrt(0.96)*31/60})
   node[midway,right] {$r_1$};
 \draw[densely dashed] ({-17/45},0) -- ({-17/45-0.2*31/90},{sqrt(0.96)*31/90})
   node[midway,left] {$r_2$};
 \node[below left] at (-1,0) {$-1$};
 \node[below right] at (1,0) {$1$};
\end{tikzpicture}
\caption{An axial section for $k=1/5$ and $t'=t=0.42$.
The plane is tangent to both inner balls. Increasing $t'$ moves it
away from both centers.}\label{fig:axial}
\end{figure}

To estimate the total volume let $R_i$ denote the radii at $t=1/2$.
Direct expansion gives
\[
 8(1+k)^6\big(4(R_1^3+R_2^3)-1\big)
  =48k^3+168k^4+144k^5-8k^6\ge0 .
\]
Since $r_i\ge 0.84R_i$, the two balls account for an uncovered
fraction of at least
\[
 0.0055(r_1^3+r_2^3)
 \ \ge\ 0.0055\,\frac{0.84^3}{4}
 \ =\ 0.000814968 .
\]
\end{proof}

\section{From edge balls to upper density}\label{sec:global}

First consider a nonempty finite packing of $N$ unit-edge tetrahedra.
Write $\mathcal T$ for its union and $\mathcal E$ for its list of $6N$ edges,
retaining multiplicities even on coincident segments. We use the
distance $D$ to the set of \emph{all} vertices of this finite packing.
Write $h=\sqrt{2/3}$ for the altitude. We will use the elementary
inequalities $h>0.81649$ and $\sqrt{3}>1.732$.

\begin{lemma}[Second moment of vertex distance]\label{lem:edge-moment}
With arc length denoted by $d\ell$,
\[
  \sum_{e\in\mathcal E}\int_e D(p)^2\,d\ell(p)
  \ \ge\ \frac{N}{2(7.13)^2}\ >\ \frac{N}{102}.
\]
\end{lemma}
\begin{proof}
Put $t=3.13$, $R=2.55$, and $0<s\le 1/(2(t+4))$.
Delete a length $ts$ at each end of every edge.
We claim that for every packing vertex $z$ the total remaining
length inside $B(z,s)$ is at most $12s$.

Fix one tetrahedron with vertex $z$. Its trimmed edges miss $B(z,s)$,
since the edges incident to $z$ were trimmed and each other edge is
at distance $\sqrt{3}/2$ from $z$. It occupies the fraction
\[
 \frac{3\arccos(1/3)-\pi}{4\pi}
 =\frac{3\alpha-1/2}{2}>0.043
\]
of the sphere of radius $Rs$ about $z$, by spherical excess and $Rs<h$.
Every other tetrahedron contributes at most one trimmed segment to
$B(z,s)$. Indeed, opposite edges have distance $1/\sqrt{2}>2s$,
and points on adjacent trimmed edges at distances $u,w\ge ts$ from
their common vertex have squared separation $(u-w)^2+uw\ge t^2s^2$.

Translate $z$ to the origin and use $s$ as unit of length. Consider
a contributing segment of length $L>0$ inside the unit ball. Write
$q$ for the foot of the perpendicular to its line, $x=|q|$ and
$y=\sqrt{1-x^2}$. The segment has axial coordinates in $[-y,y]$
relative to $q$, so $L\le 2y$. Both original edge endpoints lie at
axial distances at least $t+L-y$ on their respective sides of $q$.
Indeed, if $[l,l+L]$ is the contributing interval, the original
endpoints have coordinates at most $l-t\le y-L-t$ on the left
and at least $l+L+t\ge -y+L+t$ on the right. The larger endpoint distance is at least $1/(2s)$.

Let $n_1,n_2$ be the two outward unit normals at this edge, and
$a_i=n_i\cdot q$. Each of the other two outward normals projects
onto the plane perpendicular to the edge as $-(n_1+n_2)/2$, since
distinct normals have inner product $-1/3$. Its axial component has
magnitude $h$. Thus the plane through the endpoint at distance $w$
has half-space threshold
\[
 d(w)=hw-(a_1+a_2)/2
\]
in the convention $n\cdot X\le d(w)$. The farther plane has
threshold at least $h/(2s)-1>R$. Let $d$ be the nearer threshold.

We show that the tetrahedron covers at least $0.0798L$ of the
sphere of radius $R$. If $d\ge R$, Lemma~\ref{lem:shift} gives
the lower bound
\[
 \alpha-\frac{x}{2\sqrt{3}R}\ \ge\ 0.1596y\ \ge\ 0.0798L,
\]
by Cauchy--Schwarz, since $0.1959^2>0.1596^2+1/(12R^2)$.
If $d<R$, subtract the additional spherical cap fraction
$(R-d)/(2R)$ from the signed-threshold estimate of
Lemma~\ref{lem:shift}. Writing $a^+=\max(a,0)$, the result is at least
\begin{align*}
 \alpha-\frac{R-d+\big((-a_1)^++(-a_2)^+\big)/2}{2R}
 &\ge \alpha-\frac{R-ht-hL+hy+(a_1^++a_2^+)/2}{2R}\\
 &\ge \alpha-\frac{R-ht+1}{2R}+\frac{hL}{2R}
 \ >\ 0.0798L .
\end{align*}
Here $a_1^++a_2^+\le 2x/\sqrt{3}$ by taking the longest of the
subset sums of $n_1,n_2$, and $hy+x/\sqrt{3}\le 1$.
For the last inequality $ht>2.5555$ and $h/(2R)>0.16$ suffice.

The spherical patches overlap only on sets of area zero.
Consequently the sum of the scaled lengths is less than
$(1-0.043)/0.0798<12$, proving the claim.
Restoring the original scale, the total length with $D(p)\le s$
is at most $12Nts+4N\cdot 12s$. This counts the deleted pieces
and then charges the rest to a vertex within distance $s$.
Integrating the complementary length against $2s\,ds$ yields
\[
 \sum_{e\in\mathcal E}\int_e D(p)^2\,d\ell(p)
 \ \ge\ N\int_0^{1/(2(t+4))}2s\big(6-12(t+4)s\big)\,ds
 =\frac{N}{2(t+4)^2}.
\]
\end{proof}

\begin{lemma}[Overlap of variable-radius balls]\label{lem:overlap}
Put $c=0.0845$, $r(p)=cD(p)$, and let $f(p)$ be the volume fraction
outside $\mathcal T$ in $B(p,r(p))$ for $D(p)>0$. Set $f=0$ at the finitely
many exceptional points. If $\Omega$ contains all these balls and is
measurable, then
\[
 \sum_{e\in\mathcal E}\int_e D(p)^2 f(p)\,d\ell(p)
 \ \le\ A\,\operatorname{vol}(\Omega\setminus \mathcal T),
 \qquad A=\frac{15}{6.28318\,c^2}
       \left(1+\frac{c}{2(1-c)}\right).
\]
\end{lemma}
\begin{proof}
Writing $f$ as a volume integral and exchanging the order of
integration, the left side becomes
\[
 \frac{3}{4\pi c^2}\int_{\Omega\setminus \mathcal T} J(X)\,dX,\qquad
 J(X)=\sum_{e\in\mathcal E}
   \int_{\{p\in e:\,|p-X|\le r(p),\ r(p)>0\}}\frac{d\ell(p)}{r(p)} .
\]
Fix $X\notin \mathcal T$, set $d=D(X)>0$, and put $u=cd/(1-c)<0.09231d$.
The distance function is $1$-Lipschitz, so every contributing $p$
satisfies
\[
   |p-X|\le u,\qquad r(p)\ge cd/(1+c).
\]
For a contributing edge, let $w$ be the distance from $X$ to
its line. The perpendicular foot lies inside the edge, since
otherwise some endpoint would be within $u<d$ of $X$.
The distances along the edge from the foot to either endpoint
are at least $\sqrt{d^2-w^2}$. Thus the two nonincident planes
have inward clearance at $X$ of at least
\[
 h\sqrt{d^2-w^2}-w
 \ >\ (0.81649\cdot 0.9957-0.09231)d\ >\ 0.72d .
\]
Every other edge of this tetrahedron is in at least one of
these two planes. As $u<0.72d$, no other edge of the tetrahedron
contributes. On the sphere of radius $0.72d$ about $X$ the
tetrahedron cuts out a translated wedge. By Lemma~\ref{lem:shift} its fractional area
is at least
\[
  \alpha-\frac{w}{1.44\sqrt{3}\,d}>0.158 .
\]
Hence at most six edges contribute.

For at most five edges, integrate separately along the two
half-lines from each perpendicular foot. On a nonempty side let $T$
be the largest contributing axial distance, attained by compactness.
If $T=0$ the integral is zero. Otherwise $r(T)\ge T$, and for
$0\le z\le T$ the Lipschitz bound gives $r(z)\ge T-c(T-z)$.
The integral on this side is bounded by
\[
 \int_0^T\frac{dz}{T-c(T-z)}
 =\frac{-\log(1-c)}{c}
 \ \le\ 1+\frac{c}{2(1-c)}
\]
by the power series for the logarithm.

For six edges with distances $w_i$, summing their spherical
fractions gives
\[
 \sum_{i=1}^6 w_i/d \ \ge\ (6\alpha-1)1.44\sqrt{3}>0.437,
 \qquad \frac{1}{6}\sum_{i=1}^6 w_i/u>0.78.
\]
Each contributing length is at most $2\sqrt{u^2-w_i^2}$.
Concavity of $\sqrt{1-z^2}$ on $[0,1]$ and the lower bound
for $r(p)$ imply
\[
 J(X)\le 12\sqrt{1-0.78^2}\,\frac{1+c}{1-c}<10 .
\]
Thus $J(X)\le 10(1+c/(2(1-c)))$ in all cases. Multiplying by
$3/(4\pi c^2)$ and using $2\pi>6.28318$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:local}, $f(p)\ge b$ at every edge point with $D(p)>0$,
uniformly over all finite packings. The two lemmas give
\[
 \frac{bN}{102}\le A\,\operatorname{vol}(\Omega\setminus \mathcal T).
\]
In an arbitrary packing $\mathcal P$, keep just the tetrahedra meeting a ball
$B(X,L)$, and recompute $D$ in this finite packing. Finiteness
follows from disjoint interiors, diameter one and positive volume
$v=\sqrt{2}/12$. The enlarged ball $\Omega=B(X,L+2)$ contains their
union $\mathcal T$ and all edge balls, as $D(p)\le 1/2$ on every edge.
The bound, trivial also if $N=0$, now gives
\[
 \frac{\operatorname{vol}(\mathcal T\cap B(X,L))}{\operatorname{vol}(B(X,L))}
 \ \le\ \frac{Nv}{\operatorname{vol}(B(X,L))}
 \ \le\ \frac{102vA}{102vA+b}\left(1+\frac{2}{L}\right)^3 .
\]
The retained packing agrees with the original one in $B(X,L)$.
Taking the upper limit, uniformly in $X$, and inserting the local
bound $b=0.000814968$ and $v<0.117852$, we obtain
\[
 \rho(\mathcal P)\ \le\ 1-\frac{b}{102\cdot 0.117852\,A+b}
   =1-\frac{8855233646149891}{45686599355233646149891}.
\]
\end{proof}

\section*{Computation and provenance}
The companion file \href{https://github.com/Raven1119/tetrahedron-packing-bound/blob/f4a62ff43cef8614709c5de22f4b9e25214f606c/verify.py}{\texttt{verify.py}}~\cite{Verifier} checks the finite inequalities
using Python 3.9 or later with only the standard library and integer
or rational arithmetic.
The command \texttt{python3 -I verify.py} runs the full calculation
with assertions enabled. The tests use the weights, intervals and
rounding rules in the text. No optimization solver, external tables
or random seeds are required. The geometric reductions and analytic
error estimates are proved in the text. The three subdivisions
visit $440\,189$, $949\,480$ and $6\,041$ boxes. The remaining
grid computation treats $190$ cap-distance intervals.

Krylov, a multi-agent research system, was used to develop the bound,
search for certificates and check intermediate results. Further
AI assistance was used to reconstruct the argument, simplify the
certificates, write and test the verification program, and prepare
this manuscript. In particular the final cap computation uses its
own short weight lists. The exploratory calculations used the
dual tables accompanying Xiang's preprint \cite{Xiang}.

\end{document}